%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{Two Holevo informations always have a common classical model}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

%% file: preamble.tex
\usepackage{amsmath,amssymb}

\usepackage{tikz}

%% file: abstract.tex
Two Holevo information values can never certify that an ensemble is quantum. For any two input laws on $n$ signals, a single classical channel with $n$ outputs reproduces both values exactly. This output count is sharp. The proof chooses compatible thresholds for the signals, turning a scalar entropy inequality into a trace inequality.

Four readings already suffice to defeat exact simulation. For three equally spaced real lines the best maximum error at the uniform law and the three uniform pairs is $\log(4/3)/6$ nats. We derive a general displacement test and a separate construction matching all first derivatives at one prior.

For prediction, preserving two numbers is too weak. We preserve a whole binary testing curve at controlled information cost. As a consequence quantum memory cannot improve prediction at any budget when the conditional target laws lie on an affine line.

%% file: manuscript.tex
\section{Matching two readings with the same channel}

Change the letter frequencies at weekends but keep the signals.
Can these two information values certify that the signals are
quantum? We allow one classical replacement for both days.
It need only match the numbers.

Try this with three signals. Put them on the three lines in
the left panel. On the right, a point gives the probabilities of
sending the signals. Start at the center and move to the midpoint of
one side. One classical channel can reproduce both readings.
Can it also reproduce the other two midpoints?

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\foreach \a in {0,60,120}{\draw[thick] (\a:1.2)--(\a:-1.2);}
\begin{scope}[shift={(5,0)}]
\draw[thick] (90:1.45)--(210:1.45)--(330:1.45)--cycle;
\foreach \a in {30,150,270}{
 \draw[dashed] (0,0)--(\a:.725);
 \fill (\a:.725) circle (2.3pt);
}
\draw (0,0) circle (2.5pt);
\end{scope}
\node at (0,-1.47) {three signal lines};
\node at (5,-1.47) {four input laws};
\end{tikzpicture}
\caption{The open circle uses every letter equally. Each filled dot
omits one letter and splits the mass equally between the other two.
Any two of these four readings admit an exact common classical model.
All four together force positive error.}
\end{figure}

The example leaves a deliberate gap. A four-reading obstruction
does not decide what three arbitrary readings can do.

Beigi and Gohari~\cite[Theorems~3 and~4]{bg} study when a
classical channel can simulate the whole information function.
We keep only two readings and allow any number of letters.

\input{sections/claim}

The first proof moves from posterior distributions to a scalar
inequality and then to a trace inequality by Frenkel's
formula~\cite[Theorem~6]{fr}. The displacement test asks how far a
single simulation can go wrong. Its classical loss is also the
privacy funnel for a uniform source observed through a symmetric
channel. Indeed the loss is the information between that observation
and the simulated output, by the chain rule. Dikshtein and
Shamai~\cite[Theorem~4]{ds} give an initial segment for symmetric
channels. We derive the full polygon for these displacements.
Its small-displacement limit recovers the entropy--coincidence
bound of Harremo\"es and Tops\o e~\cite[Theorem~2.6]{ht}.

There is a second way to ask for a third reading. Suppose the
two original priors arise by conditioning a source on a future bit.
The unconditioned prior is a mixture of them. Does quantum memory
help predict the bit at fixed information cost? In the last
section we answer this for every budget. One binary testing
curve determines the required posterior mean. We construct a
posterior with that mean by pricing successive splits of the
ordered source letters. The spectral tests at different splits
need never form a joint measurement.

\input{sections/proof}

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed
the arguments, compared them with prior work and wrote the paper.
Separate AI readings examined the two-prior and tangent arguments.
An additional reader checked the sharp output count assuming the
comparison theorem.
An internal reader checked the finite displacement theorem.
An AI reader contributed to the segment and prediction arguments.
A separate reader subsequently checked the selected proofs,
including the two converse constructions.
The manuscript has not undergone external peer review or formal verification. Human mathematical review is pending.

%% file: sections/claim.tex
\section{The information region}\label{the-information-region}

\begin{statementblock}{Theorem}{pair}{Two input laws}

Let \(\rho_i\) be density matrices in any common finite dimension, \(i=1,\ldots,n\). With \(S\) denoting von Neumann entropy set

\[ \chi_p=S(\textstyle\sum p_i\rho_i)-\sum p_iS(\rho_i).\]

For any two probability vectors \(p,q\) there is a classical channel \(W\) with at most \(n\) outputs satisfying

\[                     I_p(W)=\chi_p,\quad I_q(W)=\chi_q.        \tag{1}\]

Classical channels are included as diagonal matrices. Output size may change. One application is to any lower bound on information at \(q\) given a lower bound on capacity. Choose \(p\) maximizing the Holevo quantity. The classical witness retains the reading at \(q\) and has capacity at least \(\chi_p\). If exact capacity is required, an independent flagged erasure reduces both readings proportionally. Consequently the infimum at prescribed capacity and prior is identical in the two models.

\end{statementblock}

%% file: sections/proof.tex
\section{A scalar inequality that also works for matrices}\label{sec:1}

To prove (1), the classical region is compact and convex. Under uniform input let \(r\) be the posterior vector given the output. Any law of \(r\) with uniform mean gives a channel by multiplying that law by \(n r_i\) to obtain row \(i\). Both informations are expectations of continuous functions of \(r\), by the entropy formula below. Caratheodory in dimension \(n+1\) gives compactness and \(n+2\) points. One can drop one point if all these points are needed by this representation. Indeed for an affinely independent simplex with the target strictly interior move its first vertex continuously on the graph to its second, by moving the posterior on a segment. At the first degeneracy or first loss of strict interior, the point is still in the closed simplex by compactness and at most \(n+1\) vertices suffice. For support directions with equal signs the simultaneous extrema are obvious, attained by revealing everything or nothing. For opposite signs exchange \(p,q\) as needed and maximize \(\lambda\chi_p-\chi_q\) with \(\lambda>0\). By compactness of the classical region construction and continuity it suffices to use positive priors and \(\lambda p_i\ne q_i\) throughout.

Write \(\phi(x)=x\log x\) with \(\phi(0)=0\). For positive semidefinite matrices \(X_i=q_i\rho_i\), set \(c_i=\lambda p_i/q_i\) and

\[ A=\sum X_i,\quad B=\sum c_i X_i,\qquad
 E(X)=\operatorname{Tr}\left[\phi(A)-\phi(B)+
                    \sum(c_i-1)\phi(X_i)\right].                 \tag{2}\]

The objective differs from \(E\) only by constants fixed by the traces. The scalar version \(E(x)\) on a single column is homogeneous of degree one. For a classical channel use columns \(x_i=q_i W_i(y)\) and sum their values. The best value at row sums \(q\) is the concave envelope on the simplex at \(q\). Its supporting hyperplane there gives a scalar bound \(E(x)\le\ell\cdot x\) for every \(x\ge0\), tight in expectation. Thus separation proves (1) once we show

\[  E(x)\le\ell\cdot x\ \text{for all } x\ge0
       \quad\Longrightarrow\quad
  E(X)\le\sum_i\ell_i\operatorname{Tr}X_i.                       \tag{3}\]

\section{Finding matching thresholds}\label{sec:2}

Use \(H\) for indices with \(c_i>1\), \(L\) for those with \(c_j<1\) and \(d_i=|c_i-1|\). Assume first that \(H\) is nonempty, with all \(X_i\) positive definite. Use the common reference

\[                 T=\sum_{i\in H}d_i X_i.\]

Our aim is to compare the positive parts of \(A-uT\) and \(B-vT\) against those of \(X_j-s_jT\) for \(j\in L\). The right thresholds depend only on the low coefficients of the scalar bound.

For \(j\in L\) let \(a_j=c_j/d_j\), \(K_j=\exp(-\ell_j/d_j)\). Set

\[ D(r)=r-1+\sum_{j\in L}d_j K_j r^{-a_j},\qquad
 N(r)=rD'(r)-D(r)=1-\sum_{j\in L} K_j r^{-a_j}.\]

There is a largest positive root \(r_*\) of \(D\). Indeed for nonempty \(L\) take \(r\) with \(\sum K_j r^{-a_j}=1\) and test (3) on the scalar vector supported there with entries \(K_j r^{-a_j}\). Writing \(b=\sum c_j K_j r^{-a_j}\) gives \(b\log(r/b)\le0\), hence \(D(r)=r-b\le0\). Also \(D\) is strictly convex and tends to infinity at infinity. For empty \(L\) simply use \(r_*=1\).

As \(r\) decreases from infinity to \(r_*\) use

\[ u=1/D(r),\quad v=ru,\quad s_j=u K_j r^{-a_j},\quad
 x=u-\sum_{j\in L}s_j=N(r)/D(r).\]

Here \(u\) increases from zero to infinity and

\[ v=1+x+\sum_{j\in L} c_j s_j,\quad
 \eta=\frac{d\log v}{d\log u}=\frac{N}{rD'}\in(0,1),\quad
 d_j\,d\log s_j=d\log u-c_j\,d\log v .                           \tag{4}\]

Indeed \(D'>0\) and \(N>0\) above \(r_*\), since \(N(r_*)=r_* D'(r_*)\ge0\) and \(N'=rD''\ge0\). Thus \(v\) increases from one to infinity, and \(s_j\) from zero to infinity.

Crucially, \textbf{\(x\) increases strictly from zero to infinity}. For nonempty \(L\), \(N'/D'=rD''/D'\) strictly decreases with \(r\), as the numerator decreases and the denominator increases. Integrate from \(r_*\) to get \(N/D>N'/D'\). At a simple root the numerator of \(N/D\) stays positive, at a double root it vanishes to first order only. Empty \(L\) gives \(x=u\) directly.

\section{The trace comparison}\label{sec:3}

Write \(P(Y)=\operatorname{Tr}Y_+\), the sum of positive eigenvalues. It is subadditive and positively homogeneous by maximization of \(\operatorname{Tr}MY\) over \(0\le M\le I\). By (4)

\[ \begin{aligned}
 (A-uT)-\eta(B-vT)
   &=(1-\eta)\sum_{i\in H}(1-d_i x)X_i
      +\sum_{j\in L}(1-\eta c_j)(X_j-s_jT).
 \end{aligned}\]

Consequently

\[ \begin{aligned}
 P(A-uT)-\eta P(B-vT)
  &-\sum_{j\in L}(1-\eta c_j)P(X_j-s_jT)\\
  &\le(1-\eta)\sum_{i\in H}(1-d_i x)_+ \operatorname{Tr}X_i.
 \end{aligned}                                                    \tag{5}\]

For \(Y\ge0\) put \(D_T(Y)=\operatorname{Tr}Y(\log Y-\log T)\). \href{https://arxiv.org/pdf/2208.12194\#page=6}{Frenkel, Theorem 6} gives for \(\delta>0\)

\[ D_T(Y)= (1+\log\delta)\operatorname{Tr}Y-\delta\operatorname{Tr}T
      +\int_\delta^\infty P(Y-tT)\frac{dt}t
      +\int_0^\delta P(tT-Y)\frac{dt}t .                          \tag{6}\]

For \(\delta=1\) use the changes \(t=s/(s-1)\) on \(s<0\) and \(s>1\) in his first identity. The derivative of the right side with respect to \(\delta\) is zero. The last term is at most \(\delta\operatorname{Tr}T\), and vanishes at \(\delta=1\) for \(Y=B\) since \(B\ge T\).

In (2) replace each trace of \(\phi\) by \(D_T\). All linear corrections cancel. Subtract \(\sum_{j\in L}\ell_j\operatorname{Tr}X_j\) and integrate (5) for \(u\ge\delta\) with \(du/u\). By (4) these integrals are exactly the first integrals in (6) for \(A,B,X_j\) with lower limits \(\delta,v(\delta),s_j(\delta)\) and coefficients \(1,-1,-d_j\). The last integrals tend to zero, including for \(B\) by \(v(\delta)\to1\). For a low row its remaining linear coefficient is

\[ 1+\log\delta-c_j(1+\log v(\delta))
       -d_j(1+\log s_j(\delta))-\ell_j=0 .\]

For high rows use \(D_T(X_i)\le-(\log d_i)\operatorname{Tr}X_i\) by operator monotonicity of log since \(T\ge d_i X_i\). The terms multiplying \(\operatorname{Tr}T\) combine to \(-\delta+v(\delta)+\sum d_j s_j(\delta)\), with sum over \(L\). Thus

\[ E(X)-\sum_{j\in L}\ell_j\operatorname{Tr}X_j
 \le\sum_{i\in H} m_i(\delta)\operatorname{Tr}X_i+o(1),            \tag{7}\]

where each coefficient depends only on the thresholds and \(c_i\). Explicitly it is

\[ \begin{aligned}
 m_i(\delta)={}&1+\log\delta-c_i(1+\log v(\delta))-d_i\log d_i\\
 &+d_i\left(v(\delta)-\delta+\sum_{j\in L}d_j s_j(\delta)\right)\\
 &+\int_\delta^\infty (1-\eta)(1-d_i x)_+\,du/u .
 \end{aligned}\]

\textbf{One scalar test identifies each coefficient.} For a given high \(i\) take \(u_i\) with \(x(u_i)=1/d_i\). Set all other high entries to zero, \(X_i=1/d_i\), and \(X_j=s_j(u_i)\) for the low entries, all now scalars. Then \(T=1\), \(A=u_i\), \(B=v(u_i)\). Every term inside a positive part in (5) for a nonzero entry changes sign at the same \(u_i\), from positive to negative. So (5) is exact, as is the high row entropy bound. Formula (7) holds with equality up to \(o(1)\) on this vector. The scalar hypothesis now gives \(\lim_{\delta\downarrow0}m_i(\delta)\le\ell_i\), proving (3).

Continuity removes positive definiteness. If \(H\) is empty add a dummy high index with sufficiently large coefficient in the majorant, then set its matrix to zero. Such a coefficient exists by normalizing the total old mass to one. At new mass \(h\) near zero the change in \(E\) is \(d h\log h+O(h)\) uniformly, since the old \(B\) is bounded below by the smallest old \(c_j\). Away from zero homogeneity and compactness bound the increment divided by \(h\), including at infinity. The case of zero old mass is immediate. This completes the proof.

\subsection{Why the number of letters suffices}\label{why-the-number-of-letters-suffices}

We improve the preliminary bound to \(n\), sharp for distinguishable signals at a positive prior. Perturb the priors to be positive with distinct likelihood ratios. Compactness of \(n\)-output channels removes the perturbation.

Fix a first reading \(0<a<H(p)\). The largest and smallest second readings there have supporting lines with opposite nonzero coefficient signs. Indeed the upper and lower boundaries are concave and convex, respectively. Both start at zero and end at \(H(q)\), with neither endpoint value possible in the interior since both priors have full support. Thus interior supporting slopes are positive and finite.

Each extreme channel can be chosen in a special form. Some letters have distinct deterministic outputs. All others use these outputs and at most one common extra output. To see this use (2) for its supporting objective, exchanging priors if needed. There may be one middle letter with \(c_i=1\). On a scalar column normalized to \(A=1\), the function \(E(X)-\ell\cdot X\) is maximal on every used column. Without high mass it is strictly concave because the low terms are strictly concave in all but at most one coordinate. So all columns without high mass merge into one.

A high letter \(i\) cannot share a column with a high or middle letter \(h\). With \(d_j=|c_j-1|\) the second derivative along an exchange is

\[   d_i/X_i+d_h/X_h-(d_i-d_h)^2/B>0\]

by Cauchy-Schwarz and \(B>d_i X_i+d_h X_h\). Every low letter \(j\) must occur by the infinite right derivative. By homogeneity the unrestricted partial derivatives at positive entries vanish after subtracting the prices. Thus \(X_j=K_j B^{-a_j}\) for the low letters.

Suppose two distinct maximizing columns use the same high letter. Go along their segment in order of increasing \(B\). Every low coordinate decreases, while \(X_i\) increases. With dots denoting changes along the segment we have

\[ X_i E''=d_i\dot X_i^2
    -\sum_{j\in L} d_j\dot X_j^2 X_i/X_j-\dot B^2 X_i/B .\]

This strictly decreases, since \(B/X_i=c_i+\sum_{j\in L} c_jX_j/X_i\) decreases. The initial second derivative is nonpositive and the initial first derivative after subtracting prices is zero. The other end cannot maximize. Thus one column per high letter suffices. With no low letters uniqueness is immediate.

To fill the interval, connect each extreme channel to the identity while retaining at least \(a\) first information. Reserve one of the remaining letters for the common output. Give each other remaining letter a separate unused symbol and move its row continuously to that symbol by linear interpolation. A decoder can reproduce the original by sending each new symbol through its original row. Now move the reserved row to the common symbol. Only this row uses that symbol. Decode its mass into the original mass there and the amounts removed from the rest of this row, in their respective proportions. All steps use at most \(n\) symbols. Relabel outputs so the two paths meet at the identity.

At each point mix every row toward one fixed distribution on the \(n\) outputs until the first information equals \(a\). The choice is unique and continuous by convexity in the channel and strict increase along a segment from zero wherever the information is positive. The resulting path connects the two extremes, so every intermediate second reading occurs. For \(a=0,H(p)\) use the constant and identity channels.

\section{One classical channel for the entire tangent plane}\label{sec:4}

\begin{statementblock}{Theorem}{tangent}{Matching first derivatives}

At any specified prior \(p\), including on the boundary, a single classical channel with at most \(2n-1\) outputs reproduces the whole vector

\[    \big(D(\rho_i\Vert F)\big)_{i=1}^n,\quad F=\sum p_i\rho_i ,\]

where the classical reference is its own mixture at \(p\). Infinite entries are allowed. For interior \(p\) this matches the value and \textbf{every first derivative} of the information at \(p\). In particular if \(p\) maximizes information, the witness has exactly the same capacity and maximizing prior.

\end{statementblock}

\begin{namedproof}{Theorem}{tangent}{Proof}

First assume \(p>0\). The classical vectors form a compact convex set. In posterior coordinates at \(p\), their entries are expectations of \(\phi(r_i/p_i)\) at fixed mean \(p\). The moving vertex argument for (1) now applies in dimension \(2n-1\). To test any linear functional with coefficients \(a_i\), write \(a=bp+v\) with \(b=\sum a_i\), \(\sum v_i=0\). The weighted sum of divergences is \(b\chi_p\) plus the directional derivative in direction \(v\). Indeed

\[ \chi_{p+tv}-\chi_p
 =t\sum v_iD(\rho_i\Vert F)-D\left(F+t\sum v_i\rho_i\Vert F\right).\]

The last term is \(O(t^2)\) by smoothness on the support of \(F\) and its minimum at zero. For classical channels this estimate is uniform over the channels since the relative perturbation is bounded by \(|t|\max_i |v_i|/p_i\). Match the readings at \(p\) and \(p+tv\) by (1) and send \(t\) to zero. Each linear functional of the quantum vector is therefore bounded by its classical maximum. Separation gives \textbf{one} channel for the vector.

With \(k<n\) active labels, first match them in at most \(2k-1\) outputs. Split one positive output proportionally across all active rows to create an atom of reference mass \(s>0\) so small that \(\log(1/s)\) exceeds every finite target. Each inactive row may interpolate between the reference and the point mass on that atom, attaining any needed finite divergence by continuity. Use one additional null output for all infinite targets. This costs at most \(2k+1\le2n-1\) outputs.

Finally a maximizing prior has all divergences at most \(\chi_p\). Indeed if a row has mass outside the support of \(F\), mixing it in with probability \(t\) raises information for small \(t\). The gain over \((1-t)\chi_p\) is the binary Holevo information for that row versus \(F\), at least \(a t\log(1/t)\) by measuring the outside mass \(a>0\). Otherwise the derivative identity in direction \(e_i-p\) gives the bound, omitting all unused rows. For the classical witness the same divergence bounds imply capacity at most \(\chi_p\) by subtracting the divergence of any new mixture to the reference. The value at \(p\) gives equality. This conclusion does not also guarantee a reading at a second prescribed prior.\end{namedproof}

\section{When can a classical tangent also have the right curvature?}\label{sec:5}

\begin{statementblock}{Theorem}{frame}{Tight frames}

Let \(v_i\) be \(n\) unit vectors in dimension \(d\) with \(\sum v_iv_i^*=nI/d\). Use the associated pure signals at the uniform prior \(p\). Set \(r=n/d\). For a prior \(q\) let \(H(q)\) be minus the second derivative of information at \(p\) along \(q-p\). The tangent can be matched together with the single number \(\sum_i H(e_i)\) precisely when \(r\) is an integer. To match the \textbf{whole} second derivative as well, the further necessary and sufficient condition is a probability law on subsets \(B\) of size \(r\) such that

\[      \Pr(i,j\in B)=|\langle v_i,v_j\rangle|^2/d
                         \quad\text{for all }i,j\]

including the diagonal. These are finite linear feasibility tests.

\end{statementblock}

\begin{namedproof}{Theorem}{frame}{Proof}

For the quantum ensemble \(\chi_p=\log d\), all tangent slopes vanish and \(1+H(q)=d\sum_{ij}q_i q_j|\langle v_i,v_j\rangle|^2\) by differentiation at the scalar average \(I/d\). For a classical experiment with random posterior \(z\) at \(p\), the corresponding quantities are \(\log n-\mathbb E h(z)\) and \(1+H(q)=n^2\mathbb E(q\cdot z)^2\), where \(h\) is Shannon entropy. The last identity follows by differentiating the finite input mixture densities, bounded by \(n\) relative to the average. Agreement on the value and curvature sum forces

\[ \log r=\mathbb E h(z)
 \ge\mathbb E[-\log\sum_i z_i^2]
 \ge-\log\mathbb E\sum_i z_i^2=\log r .\]

Equality in the two Jensen bounds requires a uniform posterior on exactly \(r\) entries almost surely. Conversely when \(r\) is integral take a uniform random \(r\)-subset for the sum test. For the full test compare quadratic coefficients, giving the displayed pair probabilities. The diagonal ensures the required mean. In either construction the row densities \(nz_i\) take values zero and \(d\), so every row divergence to the average is \(\log d\). This also recovers the entire tangent.\end{namedproof}

Three equally spaced real lines in the plane give \(r=3/2\). Thus even with three signals and one scalar measure of curvature the first-order guarantee can fail. The two Jensen bounds are standard entropy versus collision probability inequalities. The extra constraint comes from imposing the same posterior on the curvature data. This does not settle the question about three ordinary readings at arbitrary priors.

\section{A sharp test at every finite displacement}\label{sec:6}

What if a derivative is too costly to measure? Take the uniform prior \(u\) and move towards each letter by the same fraction \(t\). Negative \(t\) moves away. At the left endpoint each reading simply omits one letter. Let

\[ a=I_u,\quad p_i(t)=(1-t)u+t e_i,\qquad
 M_t=\frac1n\sum_i I_{p_i(t)},\qquad
 -1/(n-1)\le t<1 .\]

Write \(\phi(x)=x\log x\), \(c=1-t\), and for \(0\le s\le\log n\) put

\[ G_t(s)=\phi(c)+e^{-s}\big[\phi(c+t e^s)-\phi(c)\big].\]

Let \(L_t\) join the points \((\log(n/j),G_t(\log(n/j)))\) in order by straight lines for \(1\le j\le n\).

\begin{statementblock}{Theorem}{displacement}{Moving each input probability}

For classical channels \(M_t\le a-L_t(a)\). One channel with \(u\) attaining capacity achieves equality simultaneously for every \(t\). For quantum signals with Holevo information in place of \(I\), \(M_t\le a-G_t(a)\). Every pure tight frame attains this latter bound. If \(n/d\) is nonintegral, it violates the classical bound at every admissible nonzero displacement.

\end{statementblock}

The two bounds have the same origin. For the quantum bound take the uniform average state \(F\) and signals \(A_i\). Choose \(i\) uniformly and use the scalar testing law for \(A_i/n\le F\), rescaled to \(0\le T\le n\). Explicitly the conditional law has positive-part function \(\mathbb E[(T-v)_+\mid i]=\operatorname{Tr}(A_i-vF)_+\). The testing formula applied relative to \(F\) gives

\[ \mathbb E T=1,\quad \mathbb E\phi(T)=a,\qquad
 a-M_t=\mathbb E\phi(c+tT).\]

Indeed the divergences of the individual signals average to \(a\) over the new priors. The subtracted divergence is that of \(cF+tA_i\) to \(F\). All these matrices are positive even at the left endpoint.

Weight the law by \(T\). Now \(\log T\) has mean \(a\) and the mean of \(G_t(\log T)\) is exactly \(a-M_t\). Here extend \(G_t\) to all \(s\le\log n\). It is strictly convex for \(t\ne0\), since with \(w=t e^s/c\) its second derivative in the interior is

\[ c e^{-s}\left[\log(1+w)-\frac{w}{1+w}\right]>0 .\]

Jensen gives the quantum bound. For \(t\ne0\) equality requires \(T=e^a\) on its positive part and this suffices. For a pure tight frame \(F=I/d\) and the positive part has just the value \(d\).

Classically \(T=nz_i\) with \(z\) the posterior under \(u\). Unlike the separate scalar laws, these \(n\) values must add to \(n\) at each output. We show that this forces the chords. Take an interior displacement \(t\ne0\) and subtract any multiple of the information. Pointwise we must minimize

\[ \sum_i[\phi(c+t x_i)-\lambda\phi(x_i)],
 \quad x_i\ge0,\quad\sum x_i=n .\]

Every minimizer is uniform on its support after normalization. Indeed if two positive entries \(x<y\) occur, put \(A=c+tx\), \(B=c+ty\). Transferring mass between them gives the two necessary conditions

\[ \lambda=t\frac{\log(B/A)}{\log(y/x)},\qquad
 t^2(1/A+1/B)\ge\lambda(1/x+1/y).\]

Substitution and \(B-A=t(y-x)\) say that \(\sinh v/v\ge\sinh u'/u'\) with \(v=|\log(B/A)|\) and \(u'=\log(y/x)\). But \(v<u'\). For \(t>0\) this follows from \(c>0\), and for \(t<0\) from \(c+t(x+y)>0\). This contradicts strict increase on the positive axis.

Thus each supporting line of the polygon at the stated knots bounds every posterior, and averaging proves the result. For equality, mix the two adjacent subset sizes bracketing \(a\) with the interpolation weights. Choose a uniform subset of that size and a uniform posterior on it. The mean is \(u\) and all row divergences agree by symmetry. This one channel works throughout, including the endpoints by continuity. Strict convexity gives the claimed separation between knots.

\textbf{Sharp error without fixing the center.} Suppose the target is a pure tight frame and the readings are those at \(u\) and all \(p_i(t)\) for any nonempty set of admissible \(t\). How accurately can one classical channel match them in maximum absolute error? Set \(a=\log d\). The answer is the smallest \(0\le e\le\log n-a\) such that, for every requested \(t\),

\[                  L_t(a+e)-G_t(a)\le 2e.\]

For just one displacement this requires only linear interpolation.

Indeed \(B_t(x)=x-L_t(x)\) is nondecreasing and 1-Lipschitz. At a knot it is the mean information of the channel reporting a random subset of the given size containing the input. Adding one uniform missing letter degrades that channel to the next larger subset, proving monotonicity. The slope bound follows because \(G_t\) is nondecreasing on \([0,\log n]\), by \(\log(1+w)\le w\). The noiseless channel dominates every target reading, so the test passes at the right endpoint.

If the central error is at most \(e\), the mean displaced reading is at most \(B_t(a+e)\). Every target reading at that displacement equals \(a-G_t(a)\) by the common spectrum of the mixtures. This proves necessity. Conversely use the symmetric attaining channel at \(a+e\). Its displaced readings are all \(B_t(a+e)\), so the test prevents undershoot beyond \(e\). Overshoot is at most \(e\) by the slope bound and \(L_t(a)\ge G_t(a)\). The same channel therefore works even for a continuum of displacements.

For example, take three equally spaced real lines and \(t=-1/2\). Each displaced input is uniform on a pair. The following values show why allowing error at the center helps. Write \(h_2\) for the binary entropy, \(g=\log(4/3)/4\) and \(b=h_2(1/4)\).

\[ \begin{array}{l|cc}
 &\text{center}&\text{each pair}\\ \hline
 \text{three lines}&\log2&b\\
 \text{best symmetric match at exact center}&\log2&b-g\\
 \text{best symmetric compromise}&\log2+2g/3&b-2g/3
 \end{array}\]

Indeed the pair mixture has eigenvalues \(1/4,3/4\). On \([\log(3/2),\log3]\) the function \(B_t\) joins \((\log(3/2),(\log2)/2)\) to \((\log3,\log2)\) with slope \(1/2\). Thus \(b-B_t(\log2)=g\). Increasing the center by \(e\) leaves pair error \(g-e/2\) until the two errors balance. The exact four-reading error is \(\log(4/3)/6\).

\textbf{The curvature limit.} Divide the loss by \(t^2/2\) and pass to zero. For \(C_*=\sum_i H(e_i)\) and \(L\) joining \((\log j,1/j)\),

\[                    C_*\ge n^2 L(\log n-a)-n .                 \tag{8a}\]

Indeed \(G_t(s)=(e^s-1)t^2/2+O(t^3)\) at each knot and \(a-M_t=C_*t^2/(2n)+o(t^2)\). For the three real lines the least classical excess at the correct value and tangent is therefore \(3-9\log(3/2)/(2\log2)\), even when arbitrarily many outputs are allowed.

\section{A classical memory for a whole segment of priors}\label{sec:7}

Take two laws \(p^0,p^1\) of a finite source \(X\). A device stores a state \(\rho_i\) of a finite quantum memory \(Q\) given \(i\). A bit chooses the source law. Can we keep everything the memory tells us about the bit while storing less about the source itself?

\begin{statementblock}{Theorem}{prediction}{A common testing curve and affine saving}

There is one classical channel from \(X\) to \(U\) with the following properties. For every mixing probability \(s\in[0,1]\) it preserves the entire binary testing curve between the two mean states. At the interpolated prior \(p^s=(1-s)p^0+sp^1\) the information saving

\[              \chi_{p^s}(Q)-I_{p^s}(X;U)\]

is affine in \(s\) and nonnegative throughout the segment. Arbitrary classical output spaces are allowed.

\end{statementblock}

The two endpoint readings can therefore decrease. The result preserves the curvature between them. In contrast the two-prior theorem preserves the endpoints but allows the curvature to change. The channel here need not be a measurement of \(Q\).

\subsection{What the testing curve remembers}\label{what-the-testing-curve-remembers}

First take a single prior \(p\) on the active letters and probabilities \(a_i\in[0,1]\) of a bit given \(X=i\). Put

\[ X_i=p_i\rho_i,\quad T=\sum_i X_i,\quad A=\sum_i a_iX_i.\]

Restrict to the support of \(T\). Write \(P_t\) for the positive spectral projection of \(A-tT\). The convex decreasing function \(C(t)=\operatorname{Tr}(A-tT)_+\) has slopes \(-1,0\) outside \([0,1]\), so there is a unique probability \(\mu\) such that

\[            C(t)=\int(u-t)_+\,d\mu(u).\]

Indeed take its distributional second derivative. It is supported between the extreme \(a_i\). Its tail is \(\operatorname{Tr}TP_t\) except at the finitely many roots of \(\det(A-tT)\), by differentiating the trace. Furthermore

\[ \operatorname{Tr}AP_t=C(t)+t\operatorname{Tr}TP_t
                  =\int_{u>t}u\,d\mu(u)\]

away from these roots. This curve determines the optimum of every binary test with any costs, since every linear combination of \(A,T\) is a scaled pencil or its negative, or a multiple of \(T\).

For \(0\le h(u)=b+du\le1\) on the range of the \(a_i\), put \(R=bT+dA\). Then

\[ D_T(R)=\int h(u)\log h(u)\,d\mu(u).                            \tag{B}\]

Indeed apply (6) with \(\delta=1\) and \(R\le T\). Every trace \(\operatorname{Tr}(vT-R)_+\) equals the corresponding scalar integral, also for negative \(d\), since \(x_+-(-x)_+=x\). Consequently matching \(\mu\) matches the information about every finite observation with conditional probabilities affine in \(a_i\), generated independently of the memory given the source. Sum (B) over its outcomes to compute its conditional entropy.

\subsection{One inequality for every monotone split}\label{one-inequality-for-every-monotone-split}

For a Hermitian \(S\) and a Lipschitz function \(f\) on \([0,1]\) set

\[ L_S(f)=f(0)\operatorname{Tr}S+
              \int_0^1 f'(t)\operatorname{Tr}(SP_t)\,dt .\]

The two tail formulas give \(L_T(f)=\int f\,d\mu\) and \(L_A(f)=\int u f(u)\,d\mu\). We never need positivity of \(L_S\) for general positive \(S\).

For \(0\le X'\le S\) and a monotone Lipschitz function \(0<q\le1\) we claim

\[ D_S(X')-\operatorname{Tr}X'+\operatorname{Tr}S
 \ \ge\ L_{X'}(\log q)+L_S(1-q).                               \tag{B1}\]

Work on the support of \(S\) for the divergence. By (6) the left side is \(\int_0^1\operatorname{Tr}(vS-X')_+\,dv/v\). The right side makes one particular test at each \(v\). For increasing \(q\) use zero below its range and identity above. Within the range use \(I-P_t\) where \(q(t)=v\). For decreasing \(q\) use \(P_t\) there instead. To verify the formula, integrate \(\operatorname{Tr}[(vS-X')M_v]\) against \(dv/v\) with these effects \(M_v\). The identity part from \(q(0)\) to one gives the terms at zero. The remaining integral is

\[       \int_0^1 q'(t)\operatorname{Tr}[(X'/q(t)-S)P_t]\,dt\]

by monotone substitution. Plateau values do not matter. The effects need not commute, since each is tested separately.

\subsection{Building a posterior at the right price}\label{building-a-posterior-at-the-right-price}

We seek a random probability vector \(x\) with mean \(p\), \(a\cdot x\) of law \(\mu\) and \(\mathbb E H(x)\ge H(X|Q)\). Here \(H\) is entropy. Such a posterior gives the required classical channel at this prior, by taking the law of \(x\) as output reference and using densities \(x_i/p_i\).

For an arbitrary real vector \(c\), allow a bounded nondecreasing Lipschitz function \(v\) and put

\[ q_i(t)=\frac{\exp(c_i+a_i v(t))}{Z(v(t))},\qquad
 Z(r)=\sum_i\exp(c_i+a_i r).\]

Order the letters by \(a_i\). Split them into two consecutive groups, and repeat down to singletons. At each split apply (B1) twice. For \(S\) use the parent\textquotesingle s sum of \(X_i\), for \(X'\) the child\textquotesingle s sum, and for \(q\) the child\textquotesingle s share of the parent probability. The share of the higher group increases weakly since every higher-to-lower likelihood ratio does. The other share decreases weakly. Adding cancels the trace constants against \(L_S(1)\). Summing over the tree telescopes the logarithms in both models. Thus

\[ \begin{aligned}
 -H(X|Q)&=\sum_i D_T(X_i)\ge\sum_i L_{X_i}(\log q_i)\\
 &=c\cdot p+\int [u v(u)-\log Z(v(u))]\,d\mu(u).
 \end{aligned}                                                  \tag{B2}\]

Take \(v(u)\) maximizing \(ur-\log Z(r)\) over \(|r|\le K\). For nonconstant \(a\) this is the clipped inverse of \((\log Z)'\), Lipschitz for each finite \(K\) by strict positivity of the variance on that compact interval. For constant \(a\) take zero on the support. Send \(K\) to infinity by monotone convergence after subtracting the value at zero. The Gibbs entropy formula now gives

\[ H(X|Q)+c\cdot p\le
      \int\max_{a\cdot x=u}\{H(x)+c\cdot x\}\,d\mu(u).\]

Indeed the maximizing vector is the same exponential tilt of mean \(u\), with the limiting distribution on tied extreme letters at either endpoint.

This proves existence. The pairs \((\mathbb E x,\mathbb E H(x))\) from laws with the prescribed pushforward are compact and convex by weak compactness on the simplex. Extend this set downwards in its last coordinate. The last display tests every supporting direction with positive last coefficient, since the maximizing vectors just given are measurable. Horizontal directions follow by taking limits, as entropy is bounded. Separation puts \((p,H(X|Q))\) in the extended set.

\subsection{Paying no more at either endpoint}\label{paying-no-more-at-either-endpoint}

Take \(p=p^s\) with \(0<s<1\) and \(a_i=sp_i^1/p_i\), dropping unused letters. Then \(A=s\sum p_i^1\rho_i\) and \(T-A=(1-s)\sum p_i^0\rho_i\). Matching the testing curve for these two matrices matches it for the endpoint states, since the positive scalings can be undone.

Consider all posterior laws at the midpoint with its prescribed pushforward and mean. This compact convex class describes the eligible channels regardless of the mixing probability. Indeed a channel gives the law of its posterior at the midpoint. Conversely each such law realizes a channel as above. The endpoint information costs are continuous affine functionals of this law. For example for endpoint \(j\), the integrand is \(\sum_i p_i^j\phi(r_i)-\phi(\sum_i p_i^j r_i)\) with \(r_i=2x_i/(p_i^0+p_i^1)\), and \(\phi(t)=t\log t\).

In both models the chain rule writes the information at \(p^s\) as the weighted mean of endpoint informations plus information about the choosing bit. The last term agrees by (B). Thus the saving is affine. For every strictly positive weighting we already obtained a channel with nonnegative weighted saving. Compactness includes zero weights. Separating the attainable pairs from the nonnegative quadrant now gives a single channel with both savings nonnegative.

\subsection{Predicting any observation on a line}\label{predicting-any-observation-on-a-line}

\textbf{Prediction corollary.} Suppose a finite observation \(Y\) has conditional laws given \(i\) lying on one affine line. For every finite quantum memory there is a classical memory with no greater \(I(X;U)\) and exactly the same \(I(Y;U)\), where the observation and memory are independent given \(X\). For this pair of numbers \(n+2\) outputs suffice on \(n\) active letters. With unrestricted outputs the same memory preserves every postprocessing of \(Y\) simultaneously.

Indeed choose the extreme laws as endpoints and express each row as their mixture with parameter \(a_i\). Apply the single-prior construction and (B). For finite output retain the mean of the posterior and the two conditional entropies by Caratheodory in dimension \(n+1\). In particular the entire optimal prediction curve at each memory budget is classical, including for any bit.

For every real \(m>0\) the maximum of

\[                       m I(Y;Q)-I(X;Q)                          \tag{B3}\]

therefore has a classical optimizer. Only \(n\) outputs are needed for this objective. Indeed write the transition probabilities as \(h_y(a_i)=b_y+d_y a_i\). Up to an additive constant, the classical objective averages \(H(x)-mH((h_y(a\cdot x))_y)\) over posteriors \(x\) of mean \(p\). Take a linear majorant \(\ell\cdot x\) tight on average at \(p\) by the concave envelope. At most \(n\) contacts span \(p\).

\subsection{When can an optimal memory be noncommuting?}\label{when-can-an-optimal-memory-be-noncommuting}

For (B3) there is just one exception to commutation on active letters. The observation reveals a deterministic nonconstant bit with probability \(r\), otherwise erases it, and \(mr=1\). Each outcome may split by independent randomness.

Constant transitions require zero source information. Otherwise discard impossible outputs and scale the \(a_i\) to range from zero to one. For an optimal quantum memory the posterior law constructed above attains the classical optimum. Almost every posterior is a contact of the majorant. Consequently

\[ W(t)=\sum_i e^{-\ell_i}\prod_y h_y(t)^{m h_y(a_i)}
                 \le1,\quad W(u)=1\quad\mu\text{-almost surely}.\]

Use \(0^0=1\). Indeed \(\log W(t)\) is the maximum of entropy plus the mean log weight over all posteriors. Cross entropy dominates entropy, with equality at a contact when \(t=a\cdot x\).

If \(W\) is not identically one, its interior contacts are isolated by analyticity. Between contacts the testing curve is affine. The unique maximizing projection at a nonsingular point optimizes throughout such an interval by linearity. It reduces \(A,T\) by subtraction at two points. On its range and complement \(A-tT\) has opposite signs. Thus the same projection is the spectral cut of \(T^{-1/2}AT^{-1/2}\) there by congruence. Taking one such cut between each two consecutive eigenvalues shows that \(A,T\) commute. Dephasing in a common eigenbasis preserves the mean and observation blocks \(b_yT+d_yA\), but strictly decreases source information unless every row was already diagonal, by strict entropy increase under nontrivial pinching.

Suppose \(W\) is identically one. Each term near zero is \(t^{\alpha_i}\) times an analytic factor positive at zero, with \(\alpha_i=m a_i\sum_{h_y(0)=0}d_y\). All exponents are integers. After subtracting integer terms the smallest noninteger power would have positive coefficient, impossible for an analytic difference. The same holds at one. Thus the endpoint factors extend as polynomials. If any nonconstant \(h_y\) had a root outside \([0,1]\), continue to the nearest such root on that side. Every term would vanish there, since that outcome has positive probability at every letter. Hence all varying outcomes are proportional to \(t\) or \(1-t\). Their two groups have the same total coefficient \(r>0\) by normalization. The observation is an erasure of the random bit.

Now \(k=mr\) and \(j_i=k a_i\) are integers, using the extreme letters. The objective is \(kI(\mathrm{bit};Q)-I(X;Q)\). If \(k=1\) the bit is deterministic and the objective is \(-I(X;Q\mid\mathrm{bit})\). Arbitrary states constant within each bit class maximize it, allowing noncommutation.

For \(k\ge2\) absorb the splitting and erasure entropies into \(\ell\) so that \(\sum_i e^{-\ell_i}t^{j_i}(1-t)^{k-j_i}=1\). The new majorant bounds \(H(x)-k h(a\cdot x)\) with unchanged contacts, where \(h\) is binary entropy. By linear independence of the Bernstein basis the weights on group \(j\) sum to \(\binom kj\). Given \(i\), generate a uniform string \(S\) of \(k\) bits with \(j_i\) ones independently of the memory. The chain rule gives

\[ \begin{aligned}
 H(X|Q)&=H(S|Q)+H(X|S,Q)-H(S|X)\\
       &\le H(S|Q)+\ell\cdot p\le k H(S_1|Q)+\ell\cdot p .
 \end{aligned}\]

For the first inequality drop \(Q\) from the middle term and use the reference probabilities \(e^{-\ell_i}/\binom kj\) within group \(j\). Their cross entropy includes exactly \(H(S|X)\). Optimality forces equality, so \(I(S_1;S_2|Q)=0\). By \href{https://arxiv.org/pdf/quant-ph/0304007\#page=4}{Hayden, Jozsa, Petz and Winter, Theorem 6} the memory splits into a direct sum of tensor products, the two bits correlated only with opposite factors in each block. Their bit-memory marginals agree. Thus in a normalized block each outcome matrix has forms \(L_y\otimes R\) and \(L\otimes R_y\) with \(L,R\) states. Partial traces make it proportional to \(L\otimes R\). Hence \(A,T\) commute. Dephase as before.

\subsection{Why a line is the exact boundary}\label{why-a-line-is-the-exact-boundary}

For a fixed stochastic matrix \(W\) from \(X\) to \(Y\), the following property holds exactly for \(\operatorname{rank}W\le2\). For every source law and finite quantum memory one classical memory preserves the information about every binary postprocessing of \(Y\). At rank at most two it can also save on source information. Indeed the rows sum to one, so their affine dimension is one less than the rank. Above rank two even three postprocessings can fail together, regardless of cost.

Choose three independent rows, give their inputs equal probability and store pure qubits with planar Bloch vectors

\[ n_1=(1,0),\quad n_2=(-1/2,\sqrt3/2),\quad n_3=(-1/2,-\sqrt3/2).\]

Their mean state is \(I/2\). For each coordinate axis \(e\) solve \((Wb)_i=n_i\cdot e\) on these three rows. Postprocess with probabilities \(1/2+t b_y\) of returning one, for two common sufficiently small \(0<r<s\) as values of \(t\) on the vertical axis. On the horizontal axis use only \(r\). The bits are fair. The conditional memory states have eigenvalues \(1/2\pm t/2\), since \(\sum_i n_i n_i^\top=3I/2\). Thus the information is \(g_t(1/4)\), where \(g_t(z)=\log2-h(1/2+t\sqrt z)\) and \(h\) is binary entropy.

For a classical posterior \(x\) put \(v=\sum_i x_i n_i\). Its reading is \(\mathbb E g_t((v\cdot e)^2)\). Matching both vertical values forces \((v\cdot e)^2=1/4\) almost surely. Indeed \(g_s\circ g_r^{-1}\) is strictly convex on the relevant range. In the expansion \(g_t(z)=\sum_{j\ge1}c_j t^{2j}z^j\) all \(c_j=2^{2j}/(2j(2j-1))\) are positive. Thus \(g_s'/g_r'\) is strictly increasing, by pairing distinct powers in the derivative of the ratio. Apply equality in Jensen\textquotesingle s inequality.

Thus \(|v_2|=1/2\). On these sections of the triangle \(-1/2\le v_1\le1-\sqrt3/2<1/2\). Matching the horizontal reading forces \(v_1=-1/2\) almost surely by strict increase of \(g_r\), contrary to its zero mean. This is an obstruction to simultaneous preservation. It does not imply an advantage for a single prediction objective at rank three.

\subsection{Exactly which segments admit equality throughout?}\label{exactly-which-segments-admit-equality-throughout}

Fix the endpoints. Every finite quantum memory admits a classical channel matching all readings along the segment if and only if \(a_i=p_i^1/(p_i^0+p_i^1)\) takes at most two values on the active letters.

With at most two values let \(B\) label the groups. The laws within groups stay fixed. Match the mean states of the groups by their binary testing experiment, which preserves information about \(B\) at every mixing weight by (B). Independently append one letter per group sampled from that group\textquotesingle s conditional law, substituting the true letter in its own group. This vector has the same product distribution in either group and is independent of the testing output. Reveal each coordinate \(b\) with probability \(I(X;Q|B=b)/H(X|B=b)\), independently, omitting constant groups. The chain rule gives exact matching.

Otherwise choose three consecutive distinct values. At the midpoint peel equal mass \(\delta/3>0\) from one letter of each and encode these portions by the three qubits above in one block. Give all remaining portions separate orthogonal flags identifying their letters. Conditional source entropy is \(\delta\log(3/2)\). Equality throughout would force the same testing law. Indeed the chain rule gives equal information about the choosing bit at every bias. By (B) its nonlinear part is minus the integral of \(\phi(1+t(2u-1))\) with \(t=2s-1\). Expansion at zero recovers every moment of order at least two, and mass and mean agree already.

Affinely rescale the selected levels to \(0,c,1\). In these coordinates the testing law keeps all residual masses at their levels. The qubit block contributes mass \(\delta/2\) at each eigenvalue of the trine pencil relative to its mean,

\[          u_\pm=(1+c\pm\sqrt{1-c+c^2})/3 .\]

These follow from \(\|c n_2+n_3\|^2=1-c+c^2\). Squaring gives \(0<u_-\le c/2\) and \((1+c)/2\le u_+<1\).

For a classical posterior its mean level has this law. The hinges \((-t)_+\) and \((t-1)_+\) have unchanged expectations from the source levels to that law. Conditional Jensen equality therefore prevents a letter of level \(c\) appearing at a mean outside \((0,1)\). At least \(\delta/3\) of the middle mass must occur at the two new atoms since the only other interior atom has just the residual middle mass. At these atoms all letters lie in \([0,1]\) by the same hinge test. The posterior probability \(z\) of level \(c\) is at most \(1/2\) by the bounds on \(u_\pm\). Hence entropy there is at least \(h(z)\ge2z\log2\). The total conditional entropy is at least \(2\delta\log2/3\), strictly greater than \(\delta\log(3/2)\). This contradiction proves necessity.

\subsection{Comparison and missing directions}\label{comparison-and-missing-directions}

\href{https://arxiv.org/pdf/2609.12547\#page=10}{Schmitt, Proposition 6.2 and Corollary 6.3} already give a classical testing curve and its transport under a channel. That transport alone does not bound information about the source. Our extra step pays for each ordered split from the conditional entropy. \href{https://arxiv.org/pdf/2612.44483\#page=14}{Stav, Proposition 8} considers a binary source. Here the source alphabet is arbitrary and the restriction is on the observation.

\href{https://arxiv.org/pdf/1510.01023v1\#page=16}{Grimsmo and Still, Section III B and Appendix B, (B23)} claim classical optimality more generally. We cannot justify the inference after (B23) from trace preservation under a measurement. Their operators (B14) depend nonlinearly on the conditional states, so measuring the memory and recomputing the operators need not preserve the traces. Indeed the asserted invariance under arbitrary choices of basis fails even at an optimum. Take \(X=Y\) a fair bit, orthogonal memory states and a cost coefficient \(0<\alpha<1\). The optimum \((1-\alpha)\log2\) falls to zero when measured in the complementary basis. Even with strictly positive transitions, add a sufficiently small bit-flip probability. The optimal value stays positive by continuity, and (B3) at \(m=1/\alpha\) has a diagonal optimizer. Measuring that optimizer in a Fourier basis again gives zero. This objection concerns the measurement argument. It leaves open whether some suitable basis always exists.

General transition arrays need not lie on a line. The theorem does not give arbitrary simultaneous three-prior matching.